\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Diameters and eigenvalues of the Lazebnik--Ustimenko graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Finite incidence graphs, congruence quotients and polynomial matrix factorizations},
 pdfkeywords={Lazebnik--Ustimenko graphs, diameter, eigenvalues, girth, finite fields}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\GL}{\mathrm{GL}_2}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\vcol}[2]{\begin{pmatrix}#1\\#2\end{pmatrix}}
\newcommand{\ivcol}[2]{\left(\begin{smallmatrix}#1\\#2\end{smallmatrix}\right)}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\GM}{\mathbb G_m}
\newcommand{\Am}{\mathbb A}
\title{\bfseries Diameters and eigenvalues of the\\Lazebnik--Ustimenko graphs}
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
The Lazebnik--Ustimenko graphs have large girth. We determine how
far apart their vertices can be and bound their nontrivial eigenvalues.
For each fixed dimension at least four, over all sufficiently large
finite fields, the diameter of each component equals its girth.
For every prime power $q$ and every dimension at least two, the
nontrivial eigenvalues have absolute value at most $2\sqrt q$.
Every component attains this bound from dimension four on over fields
of even order greater than four, and from dimension five on over fields
of odd square order. Both proofs use the same two elementary matrices.
For the diameter we deform a family
of closed walks to reach any prescribed edge. For the spectrum we find
a finite cover inside an arithmetic quotient of a tree.
\end{abstract}

\section{Introduction}

In a graph of girth $g$, walking less than halfway around a shortest
cycle gives the unique shortest route between its endpoints. What
happens if one walks a full turn but changes the destination?
For the graphs $D(k,q)$, over large enough fields, that many steps
suffice to reach \emph{every} vertex in the same component. Some
destinations require all of them.

The graphs of Lazebnik and Ustimenko~\cite{LU,LUW} are $q$-regular
bipartite graphs with $q^k$ vertices on each side. They are defined by
a triangular system of equations over $F=\FF_q$. Here $q$ is a prime
power and $k\ge2$. We write $CD(k,q)$ for a connected component and put
\[
                  N=\lceil k/2\rceil+2.
\]
The classical girth lower bound is $2N$~\cite{LU,LUW,T}.
Our first result proves the second assertion of Schliep's conjecture,
as recorded in~\cite[Conjecture~71, p.~50]{LW}, for each fixed $k\ge4$.
The field threshold depends on $k$.

\begin{theorem}\label{thm:diam}
For $k\ge4$ and $q\ge 8\cdot 2^{13N/3}$, every component of $D(k,q)$ has
\[
      \operatorname{diam} CD(k,q)=2N
       =\begin{cases} k+4 & k\ \text{even},\\ k+5 & k\ \text{odd}.\end{cases}
\]
\end{theorem}

The even case in the printed conjecture needs the restriction $k\ge4$.
In dimension two the diameter is four. Indeed, two points with
distinct first coordinates have a common line. Two distinct points
with equal first coordinates have none, but a third point with a
different first coordinate joins them in four steps. The dual argument
works for lines, and a point reaches any line in at most three steps.

Lazebnik and Wang~\cite[\S6.5]{LW} credit Schliep with several special
cases and Sun with the matching lower bounds for $q\ge3$, $q\ne4$.
We prove the lower bound in our range. The separate assertion for
$k=3$ is known for $q>2$~\cite[preprint, Theorem~5]{Kim}, where it is
attributed to Viglione. The binary graph in dimension three consists
of 8-cycles and has component diameter four.

The sufficient threshold grows exponentially with $k$. Already for
$k=4$ it exceeds a million, although $CD(4,5)$ has diameter eight.
Some restriction is necessary since $CD(5,5)$ has diameter twelve
instead of ten~\cite[\S6.5]{LW}. Whether a constant field threshold
suffices for every $k\ge4$ remains open, as does the separate uniform
upper bound in~\cite[Conjecture~70]{LW}.

The diameter result comes from a stronger statement about walks with
no immediate reversal. Start at any oriented edge and choose uniformly
among the $q-1$ forward choices at each step. In fewer than $2N$ steps
some edge of the required orientation is always missed. After exactly
$2N$ steps every such edge in the component has at least $1-o(1)$
times its uniform probability as $q$ grows with $k$ fixed.
Theorem~\ref{thm:mix} gives the error term. Proposition~\ref{prop:grid} shows
that, when $4\mid k$, changing just one of the last two coordinates
of a point requires two more steps than changing both.

For a $q$-regular bipartite graph $G$ let $\lambda_*(G)$ be the
largest absolute value of an adjacency eigenvalue other than $\pm q$,
or zero if there is none. We omit all copies of these two values
since $D(k,q)$ can be disconnected. On a connected component this
quantity is the second largest eigenvalue, by bipartite symmetry.

\begin{theorem}\label{thm:main}
For every prime power $q$ and every $k\ge2$,
\[
                       \lambda_*(D(k,q))\le 2\sqrt q .
\]
\end{theorem}

This proves Ustimenko's conjecture as stated in~\cite[Conjecture~1.1]{MSW} and~\cite[Conjecture~72, p.~50]{LW}.
It answers the upper-bound alternative in~\cite[Problem~73]{LW}.
For $q\le4$ the estimate follows from the degree bound.
Determining the full spectrum is a further question.
The Ramanujan bound for these graphs would be $2\sqrt{q-1}$.

\begin{corollary}\label{cor:sharp}
Every component has $\lambda_*=2\sqrt q$ if $q>4$ is even and $k\ge4$,
or if $q$ is an odd square and $k\ge5$.
\end{corollary}

Ustimenko gave an argument for a class of coset graphs~\cite[Theorem~3.1(ii)]{U}. Moorhouse, Sun and Williford~\cite[p.~2]{MSW}
report a flaw in that argument. They determined the spectrum for $k=4$.
Gupta and Taranchuk established the bound for $k=5,6$ in odd
characteristic~\cite[Theorem~1.4 and Corollary~1.5]{GT}.
The examples attaining equality can already be obtained from these
small-dimensional spectra. We give direct eigenvectors and a multiplicity
bound over odd square fields in Proposition~\ref{prop:mult}.

\paragraph{The two arguments.}
Both proofs start by putting a marked edge into a matrix. Changing
one endpoint amounts to adding a multiple of one column to the other.
Section~\ref{sec:finite} uses these operations to construct a cover.
Section~\ref{sec:tree} identifies this cover inside two levels of a
congruence quotient of the $(q+1)$-regular tree. Drinfeld's theorem
provides the spectral input. Papikian's argument for induced subgraphs
lets us discard one direction while retaining the bound on the
adjacency form. Section~\ref{sec:sharp} treats equality and applies the
same cover to Korsky's graphs in Corollary~\ref{cor:korsky}.

For the diameter we need a different property of the same matrices.
We first look for closed words representing the identity. The key is
to find a family of such words at which the product map has full
differential rank. Section~\ref{sec:return} constructs this family.
In Section~\ref{sec:target} a dilation transfers this information to
every target, proving the factorization theorem
(Theorem~\ref{thm:factor}). Section~\ref{sec:walk} deduces the diameter,
a packing bound and the walk estimate. In Section~\ref{sec:count},
Theorem~\ref{thm:cycles} counts shortest cycles in characteristic two
and explains the doubling of their leading term when $4\mid k$.
Appendix~\ref{sec:lean} specifies the scope of the formal proofs.

\paragraph{Conventions.}
We work over $F=\FF_q$. The components of $D(k,q)$ are isomorphic by
edge transitivity~\cite[Theorem~42]{LW}. In graph statements $k$ is the
dimension and $N=\lceil k/2\rceil+2$. In Sections~\ref{sec:return}
and~\ref{sec:target}, $N\ge3$ is an independent precision parameter.
We write $[X^i]P$ for the coefficient of $X^i$ in $P$ and
$\one_E$ for the indicator of a set or condition $E$.

\section{From an edge to a finite cover}\label{sec:finite}

\subsection{An edge as a matrix}
We use the presentation of $D(k,q)$ from~\cite[Proposition~38]{LW}
with positive signs on the right. A point $p$ and a line $l$ each have
$k$ coordinates in $F$. Write $x=p_1$ and call $m=l_1$ the slope
of the line. Incidence means
\begin{equation}\label{eq:first}
         p_2+l_2=xm,\qquad p_3+l_3=xl_2\quad(k\ge3
         \text{ for the second equation})
\end{equation}
and
\begin{equation}\label{eq:rest}
 p_i+l_i=\begin{cases}
   m p_{i-2} & i\equiv 0,1\pmod4,\\
   x l_{i-2} & i\equiv 2,3\pmod4
 \end{cases}
 \qquad(4\le i\le k).
\end{equation}
At either endpoint, choosing the first coordinate of a neighbour
determines the other coordinates of that neighbour successively.

We want to change one endpoint at a time. Hughes~\cite[\S3.2, p.~4]{H}
records the polynomial matrix of a walk starting from the zero edge
and the two elementary updates below. Related transfer matrices occur
in the girth problem~\cite{AFTD}. For the covering argument we start
from any edge and keep just enough coefficients to recover its endpoints.

Extend an incident pair to infinite sequences satisfying the same equations.
For example we can put all further point coordinates equal to zero and
solve for the remaining line coordinates. Over $F[[t]]$ put $B=(P\ Q)$,
where
\begin{equation}\label{eq:columns}
 \begin{aligned}
 P&=\vcol10+t\vcol{p_2}x+
             \sum_{j\ge0}\vcol{p_{4j+6}}{p_{4j+3}}t^{j+2},\\
 Q&=\vcol m1+t\vcol{l_4}{l_2}+
             \sum_{j\ge0}\vcol{l_{4j+8}}{l_{4j+5}}t^{j+2}.
 \end{aligned}
\end{equation}
The columns begin with a unitriangular matrix. The first equation in~\eqref{eq:first} says that the linear coefficient of $\det B$ vanishes.

\begin{lemma}\label{lem:columns}
The change $m\mapsto m+a$ at a fixed point and the change $x\mapsto x+b$
at a fixed line act on $B$ by right multiplication, respectively, by
\[
     U(a)=\begin{pmatrix}1&a\\0&1\end{pmatrix},\qquad
     V(b)=\begin{pmatrix}1&0\\bt&1\end{pmatrix}.
\]
The reduction of $B$ modulo $t^n$ determines the original edge for
$n\ge\lfloor(k+1)/4\rfloor+2$, in particular for $n=k+1$.
\end{lemma}

\begin{proof}
The two combinations of columns which remove the opposite endpoint are
\begin{equation}\label{eq:read}
 \begin{aligned}
  Q-mP&=\vcol01-t\vcol{p_4}{p_2}
             -\sum_{j\ge0}\vcol{p_{4j+8}}{p_{4j+5}}t^{j+2},\\
  P-txQ&=\vcol10-t\vcol{l_2}0
             -\sum_{j\ge0}\vcol{l_{4j+6}}{l_{4j+3}}t^{j+2}.
 \end{aligned}
\end{equation}
Indeed the lower entries in degree two use $l_5-mp_3=-p_5$ and
$p_3-xl_2=-l_3$. The other coefficients follow in the same way from~\eqref{eq:first} and~\eqref{eq:rest}. At a fixed point both $P$ and
$Q-mP$ are fixed, so $Q$ changes by $aP$. At a fixed line both $Q$
and $P-txQ$ are fixed, so $P$ changes by $btQ$.

Conversely, read $x,m$ from~\eqref{eq:columns} and form~\eqref{eq:read}.
All the point coordinates occur in $P$ or $Q-mP$, and all the line
coordinates occur in $Q$ or $P-txQ$. For $j\ge0$, the smallest
coordinate index occurring in degree $j+2$ is $4j+3$. Thus all
coordinates through index $k$ occur in degrees at most
$\lfloor(k+1)/4\rfloor+1$.
\end{proof}

\subsection{The graph of finite directions}
For $n\ge2$ set
\[
 R_n=F[t]/(t^n),\qquad K_n=\{g\in\SL(R_n):g\equiv I\pmod t\}.
\]
For each $s\in F$ the matrices
\begin{equation}\label{eq:roots}
 U(s)V(b)U(-s)=I+btM_s,\qquad
 M_s=\vcol{s}1\begin{pmatrix}1&-s\end{pmatrix},\qquad b\in F,
\end{equation}
form a subgroup $H_s$ of order $q$. Indeed $M_s^2=0$.

Define $\B_n$ to have points $g\in K_n$ and lines $(s,gH_s)$ with
$s\in F$. The points incident to the latter line are the $q$ elements
of the coset. Every point lies on one line in each direction $s$.
Later we will see these directions inside the $q+1$ directions of a
projective line.

\begin{lemma}\label{lem:cover}
For $n\ge\lfloor(k+1)/4\rfloor+2$, the component of $\B_n$
through $I$ covers every component of $D(k,q)$.
\end{lemma}

\begin{proof}
Fix a point in the desired component. Choose its incident line with
$m=0$ and fix one infinite extension of this edge, with matrix $B$.
We transport that extension by the elementary updates and truncate
only to read the finite endpoints. The determinant of $B$ need
not be one. An edge of $\B_n$ is
specified by a point $g$ and a direction $s$. We start at $(I,0)$
and associate to $(g,s)$ the matrix
\[
                              BgU(s)\pmod{t^n}.
\]
At the point $g$, a change of direction from $s$ to $s+a$ multiplies
this matrix by $U(a)$ on the right. At the line $(s,gH_s)$, a change
of point to $gU(s)V(b)U(-s)$ multiplies it by $V(b)$ on the right.

Follow any sequence of these changes from $(I,0)$, making the
corresponding changes to the initial edge of $D(k,q)$.
Lemma~\ref{lem:columns} gives the displayed matrix at the end, hence
the image edge is independent of the sequence. Its point depends
only on $g$, since right multiplication by $U(a)$ fixes that point.
Its line depends only on $(s,gH_s)$, by the corresponding property
of $V(b)$. The first coordinate of the opposite endpoint runs
through $F$ exactly once in either case. This gives a locally
bijective graph map. Lifting
paths proves surjectivity onto the chosen component.
\end{proof}

We will use the elementary fact that a covering lifts adjacency
eigenfunctions without changing their eigenvalues. A lifted function
on one component can be extended by zero to the other components.

\section{Two levels of a tree quotient}\label{sec:tree}

Adding a direction to $\B_n$ gives the first two levels of a
congruence quotient of a tree. We describe the arithmetic estimate
for that quotient and identify the vertices that give our cover.

\subsection{The arithmetic estimate}
Let $A=F[t]$, let $K=F((t^{-1}))$ and write $\OO=F[[t^{-1}]]$.
The vertices of the Bruhat--Tits tree $\T$ of $\mathrm{PGL}_2(K)$
are the homothety classes of $\OO$-lattices in $K^2$. The neighbours
of $[L]$ are represented by the lattices strictly between $L$ and $tL$.
They are indexed by the lines in $tL/L$, so the degree is $q+1$.

Put
\[
 \Delta_n=\{g\in\SL(A):g\equiv I\pmod{t^n}\},
 \qquad Z_n=\Delta_n\backslash\T .
\]
This is also the principal congruence subgroup of $\GL(A)$ at the same
level, since a polynomial unit congruent to one modulo $t^n$ equals one.
The quotient is bipartite by the parity of the valuation of a lattice
determinant. A vertex $v$ of $Z_n$ has mass
$\mu(v)=1/|\operatorname{Stab}_{\Delta_n}(\tilde v)|$, where $\tilde v$
is any lift. The adjacency operator $T_n$ sums the values at the images
of all $q+1$ neighbours of $\tilde v$, counting repetitions. Write
$\langle\ ,\ \rangle_\mu$ for the inner product with these vertex masses.

\begin{theorem}[Ramanujan diagram theorem, special case]\label{thm:input}
If $f$ is a finitely supported real function on $Z_n$ with weighted
sum zero on each side, then
\[
       |\langle T_n f,f\rangle_\mu|\le 2\sqrt q\,\langle f,f\rangle_\mu .
\]
\end{theorem}

We use Papikian's theorem~\cite[Theorem~4.2]{P}. The spectral estimate
comes from Drinfeld's theorem~\cite{Drinfeld} through
Morgenstern~\cite[Theorem~2.1]{M}. For the weights, orthogonal
complement and spectral bound see~\cite[(4), (15), Lemma~3.8 and
\S3.13(ix)]{P}. The corresponding result in the preprint of~\cite{P}
is Theorem~4.1. Condition (ix) and spectral symmetry bound the
quadratic form on the whole subspace with both weighted sums zero,
including any contribution of the continuous spectrum.
There is no restriction on the characteristic
or on the multiplicity of factors of the level.

The choice of a linear or projective congruence kernel makes no
difference here. For $\Gamma_1\subseteq\Gamma_2\subseteq\GL(A)$ of
finite relative index, pullback from $\Gamma_2\backslash\T$ to
$\Gamma_1\backslash\T$ intertwines adjacency. Orbit--stabilizer
multiplies each weighted sum and inner product by
$[\Gamma_2:\Gamma_1]$, so the estimate passes to the larger group.

Indeed, suppose $\gamma\in\GL(A)$ reduces to $\lambda I$ modulo
$t^{2n}$. Write $\lambda=\lambda_0(1+u)$ in $R_{2n}$ with
$\lambda_0\in F^\times$ and $u\in tR_{2n}$. Since $\det\gamma$ is
constant, $(1+u)^2=1$. In odd characteristic $2+u$ is a unit, so
$u=0$. In characteristic two $u^2=0$, hence $u\in t^nR_{2n}$.
In both cases $\lambda_0^{-1}\gamma\in\Delta_n$. Thus
$F^\times\Delta_n$ contains the level-$t^{2n}$ kernel in either
convention, taking the inverse image in $\GL(A)$ in the projective
case. Adjoining the constant scalars changes all masses by the same
factor and leaves the quotient graph unchanged.

\subsection{Which vertices and edges occur?}
For $i\ge0$ let $v_i=[\diag(1,t^i)\OO^2]$. Call the orbit of
$v_i$ under $\SL(A)$ level $i$. The stabilizers in $\SL(A)$ are
\[
 B_0=\SL(F),\qquad
 B_i=\left\{\begin{pmatrix}a&0\\c&a^{-1}\end{pmatrix}:
            a\in F^\times,\ c\in A,\ \deg c\le i\right\}\quad (i\ge1).
\]
Indeed, since the determinant is one, a homothety carrying a lattice
to its image must have valuation zero. In a basis of the lattice the
upper right entry gains a factor $t^i$ and the lower left entry a
factor $t^{-i}$. Requiring all entries to lie in $\OO$ gives the list.

The orders $q(q^2-1)$ and $(q-1)q^{i+1}$ are pairwise distinct, so the
levels are disjoint. The group $B_0$ is transitive on the neighbours
of $v_0$. For $i\ge1$, the group $B_i$ fixes $v_{i+1}$ and is transitive
on the other $q$ neighbours, which include $v_{i-1}$. In fact varying the
coefficient of $t^i$ in $c$ with $a=1$ gives every lower unipotent
transformation on the residue space. Connectivity now shows that these
levels exhaust the tree. There is one edge orbit between each pair of
consecutive levels and there are no other edges.

\begin{lemma}\label{lem:induced}
The graph $\B_n$ is induced on level zero and a subset of level one
in $Z_n$. Its vertices have mass one, and each of its neighbours is
counted once in the adjacency sum at a vertex.
\end{lemma}

\begin{proof}
Reduction maps $\SL(A)$ onto $\SL(R_n)$. To see this, the first column
of a determinant-one matrix over the local ring $R_n$ has a unit entry.
Elementary row operations therefore reduce the matrix to diagonal form.
To handle row interchange up to sign and diagonal matrices use
\[
 w(u)=U(u)\begin{pmatrix}1&0\\-u^{-1}&1\end{pmatrix}U(u)
     =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix},
 \qquad w(u)w(-1)=\diag(u,u^{-1}).
\]
Each elementary factor lifts. Thus at level $i$ the vertices of the
quotient are the cosets of the image of $B_i$ in $\SL(R_n)$.
Reduction at $t=0$ gives $\SL(R_n)=K_n\rtimes\SL(F)$, so level zero
is indexed by $K_n$.

Let $B=B_0\cap B_1$ be the constant lower triangular subgroup. It
stabilizes the first edge, and $B_1=V(F)B$. The edges out of level
zero are indexed by
\[
        \SL(R_n)/B \simeq K_n\times\PP^1(F).
\]
Here $B$ fixes the direction of $\ivcol01$, which $U(s)$ takes to
the direction of $\ivcol s1$. Retain these $q$ finite directions.
The edge $(g,s)$ then runs from $g$ to the coset of $gU(s)$ modulo
the image of $B_1$. Reduction at zero recovers the direction from
the latter coset. For a fixed $s$, two points give the same coset
exactly when they differ on the right by an element of
\[
 K_n\cap U(s)\overline B_1 U(-s)=U(s)V(F)U(-s)=H_s ,
\]
since an element of the image $\overline B_1=V(F)B$ reduces to the
identity at zero precisely when its constant factor is trivial.
In particular no edge in the discarded direction
has a retained endpoint at level one.

Finally $B_0$ and $B_1$ intersect $\Delta_n$ trivially since $n\ge2$.
The same holds for their conjugates in $\SL(A)$ by normality. Thus the vertex
masses are one. Distinct edges at a lift give distinct edge orbits,
and the coset description shows that each retained pair is joined by
at most one edge.
\end{proof}

\subsection{Removing a direction}
\begin{proposition}\label{prop:directions}
For every $n\ge2$, $\lambda_*(\B_n)\le2\sqrt q$. If $q>4$, the graph
$\B_n$ is connected.
\end{proposition}

\begin{proof}
For a connected induced subgraph the spectral step is
Papikian's Theorem~3.9~\cite{P}. We give the extension-by-zero
argument to handle all components at once and deduce connectivity.
Let $h$ be any real function on $\B_n$ whose sum on each side is zero,
and let $f$ be its extension by zero to $Z_n$. By Lemma~\ref{lem:induced},
$f$ has weighted sum zero on each side and
\[
  \langle f,f\rangle_\mu=\langle h,h\rangle,\qquad
  \langle T_n f,f\rangle_\mu=\langle A_{\B_n}h,h\rangle ,
\]
where $A_{\B_n}$ denotes ordinary adjacency. The values of $T_n f$
outside the retained graph disappear from the inner product.
Theorem~\ref{thm:input} gives the required bound on the Rayleigh
quotient.

Every eigenfunction with eigenvalue different from $\pm q$ has the
two zero sums by orthogonality to the constant function and the
bipartition sign. If the graph were disconnected, two components
would give a nonzero linear combination of their indicators with
the two zero sums, since each component has equal sides. Its
Rayleigh quotient would be $q$, impossible for $q>4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lift an eigenfunction on a component of $D(k,q)$ to the component
of $\B_{k+1}$ in Lemma~\ref{lem:cover} and extend it by zero.
Proposition~\ref{prop:directions} applies.
\end{proof}
\section{Why the constant is sharp}\label{sec:sharp}

\subsection{Even fields}\label{subsec:even}
For these fields the lower bound also follows from the known spectrum
in dimension four~\cite[Lemma~2.1 and Theorem~5.1]{MSW} by lifting along
the coordinate projections. In characteristic two we can produce the eigenvalue $2\sqrt q$ by
arranging for a character sum to detect a plane over $\FF_2$.

\begin{proof}[Proof of Corollary~\ref{cor:sharp} for even $q$]
Let $\psi(z)=(-1)^{\tr_{F/\FF_2}(z)}$. Choose $w\in F\setminus\{0,1\}$
and put $v=w^2$, $b=v^2+v$ and $\tau=v+1+w$. Then
\[
 Q(x)=(x^2+\tau x)^2+bx=x(x+1)(x+v)(x+v+1)
\]
has as its zero set $S=\{0,1,v,v+1\}$. For a point $p$ and a line $l$
define
\[
   A_p=p_3+xp_2+bp_4+\tau p_2,\qquad
   B_l=l_3+b(l_4+ml_2)+\tau l_2.
\]
On an incident pair the first three equations give
\[
       A_p+B_l=m(x^2+\tau x)+m^2bx.
\]
Since $\psi(z)=\psi(z^2)$, squaring the first summand inside the
character gives
\[
                  \psi(B_l)=\psi(A_p)\psi(m^2Q(x)).
\]
Squaring permutes $F$, so summing the right hand side over the lines
through $p$ gives $q\psi(A_p)\one_S(x)$ by character orthogonality.

Now put $h(p)=\sqrt q\,\psi(A_p)\one_S(x)$ and $h(l)=2\psi(B_l)$.
At a point the sum of $h$ over its neighbours is $2q\psi(A_p)\one_S(x)$.
At a line exactly four neighbouring points contribute, each with
value $\sqrt q\,\psi(B_l)$. Thus $Ah=2\sqrt q\,h$. The vector is
nonzero on every line, and $2\sqrt q<q$. Theorem~\ref{thm:main} gives
equality on every component.
\end{proof}

\subsection{Odd square fields}
Suppose $q=r^2$ is odd and let $E=\FF_r$. The existence of the
eigenvalue $2r$ can also be deduced from~\cite[Lemma~5.4]{GT} by
evaluating Gauss sums of characters trivial on $E^\times$.
Indeed for such a nontrivial character $\chi$ and a nonzero $u$ of
relative trace zero, the Gauss sum for the canonical additive character
is $r\chi(u)$. The sum of $\chi$ on the trace-zero fibre is
$(r-1)\chi(u)$, and on each other fibre it is $-\chi(u)$ by scaling.
We give a direct construction using the lines of the affine plane
$F$ over $E$.

\begin{proposition}\label{prop:mult}
Let $r$ be an odd prime power and $q=r^2$. For $k\ge5$ every
component of $D(k,q)$ has eigenvalues $\pm2r$,
each with multiplicity at least $q^2(q-1)(r-1)/4$.
\end{proposition}

\begin{proof}
First take $k=5$. We use the change of coordinates of Gupta and
Taranchuk~\cite[Lemma~2.1]{GT}, scaling the last coordinate by
$1/2$. Write $p=(x,y,h,j,z)$ and $l=(m,L,H,J,Z)$ and put
\[
             A=z+y^2/2,\qquad B=-mH-Z+L^2/2 .
\]
On an edge $A-B=xmL+(y^2-L^2)/2=(xm)^2/2$. We first construct
eigenvectors using just this last identity.

Let $M=\{u\in F^\times:u^2\in E^\times\}$. Every nonzero element
of $E$ has two square roots in $F$, so $M$ is a subgroup of order
$2(r-1)$. Choose a real function $v$ of sum zero on $F^\times/M$
and a real function $C$ of sum zero on $F/E$. View them as functions
on $F$, setting $v(0)=0$. The point and line parts of our vector are
\[
                  v(1/x) C(A), \qquad v(m) C(B),
\]
where we give the first expression value zero at $x=0$.

For $x\ne0$ and each coset $aM$,
\begin{equation}\label{eq:coset}
 \sum_{m\in aM} C\big(A-(xm)^2/2\big)
       =\big(2r\,\one_{xa\in M}-2\big)C(A).
\end{equation}
If $xa\in M$, all the shifts are in $E$. Otherwise the line
$(xa)^2E$ maps bijectively onto $F/E$. Each nonzero class occurs
twice, leaving minus twice the value at the omitted class.
Weighting~\eqref{eq:coset} by $v(a)$ and summing over cosets gives
the required neighbour sum. At $x=0$ the sum vanishes. At a line,
use $A=B+(xm)^2/2$ and group the nonzero $x$ into cosets in exactly
the same way. Inversion permutes the cosets, so the distinguished
one now contributes $2r\,v(m)C(B)$. At $m=0$ the sum again vanishes.

To count independent choices, first replace $E$ in the additive
quotient by any direction $D=\delta^2 E$ with $\delta\in F^\times$.
There are $(r+1)/2$ such directions, indexed by $F^\times/M$.
Choose one representative $\delta$ for each, and replace $v(1/x)$
by $v(\delta/x)$. The distinguished coset in~\eqref{eq:coset} is now
$(\delta/x)M$.

Next choose $s,t\in F$ and replace $x,m$ in the arguments of $v$
by $x+s,m+t$. Replace $A,B$ in the arguments of $C$ by
\[
 \begin{aligned}
 A_{s,t}&=A+t(h+xy)+s j+2st y+t^2(x+s)^2/2,\\
 B_{s,t}&=B-tH-s(J+mL)-2stL-s^2(m^2/2+tm).
 \end{aligned}
\]
Indeed $h+H+xy=x^2m$ and $j+J+mL=xm^2$, so that
$A_{s,t}-B_{s,t}=(x+s)^2(m+t)^2/2$. This proves the same
eigenvector equations for every translate.

It suffices to check independence on points. For distinct pairs
$(s,t)$ the spaces are orthogonal. With $x,y$ fixed the two affine
forms in $h,j,z$ have independent coefficient vectors $(t,s,1)$,
so their values range uniformly over $F^2$. For the same $(s,t)$
and distinct directions $D_1,D_2$, orthogonality follows from the
bijection $F\to F/D_1\times F/D_2$ given by the two quotient maps.
Finally, for fixed $(s,t,D)$, the variables $x+s,A_{s,t}$ range
independently. Products of basis functions therefore span a space
of dimension $((r+1)/2-1)(r-1)$. Multiplying by $q^2(r+1)/2$
gives the claimed dimension.

The graph $D(5,q)$ is connected for odd $q\ge9$~\cite[Theorem~64]{LW}.
Projection onto the first five coordinates maps each component in
higher dimension onto it, since one can lift a walk from any preimage
by specifying first coordinates. Thus the vectors remain independent
on every component. Negate the line part to get $-2r$.
\end{proof}

Since $2r<q$, this completes the proof of Corollary~\ref{cor:sharp}.
\subsection{The graphs of Korsky}\label{sec:korsky}

For $a\ge7$ and $q$ even, Korsky~\cite[Section~2]{K} constructs a
$q$-regular bipartite graph with no cycle of length $2a$. Each side
has $q^{2r+c}$ vertices, where $r=\lfloor a/2\rfloor$ and
$c=\lfloor a/3\rfloor$. To describe it in our coordinates, conjugate
Korsky's matrices by the matrix interchanging the two axes. This sends
$\ivcol1s\begin{pmatrix}s&1\end{pmatrix}$ to $M_s$
in~\eqref{eq:roots}, since the characteristic is two.

The points are the elements of $K_{r+1}/L$, where
\[
 L=\left\{(1+u)I+\beta t^r E_{21}:
      u=\sum_{a/3<j<a/2} u_jt^j,\quad u_j,\beta\in F,\quad
      \beta=0\ \text{if $a$ is odd}\right\}.
\]
Here $E_{ij}$ is a matrix unit. This subgroup is central since the
term of degree $r$ commutes modulo $t^{r+1}$ with every matrix
congruent to $I$ modulo $t$. A line of direction $s\in F$ is a
coset of the image of $H_s$, with incidence given by membership.

\begin{corollary}\label{cor:korsky}
For $a\ge7$ and even $q>4$, Korsky's graph is connected and has
$\lambda_*=2\sqrt q$.
\end{corollary}

\begin{proof}

Every element of $L$ is trivial modulo $t^3$. Reduction to $K_3$
is onto by the elementary lifting argument in Lemma~\ref{lem:induced}.
Thus there are coverings
\[
             \B_{r+1}\ \longrightarrow\
             \text{Korsky's graph}\ \longrightarrow\ \B_3 .
\]
Indeed the direction labels are preserved and both maps are injective
on each $H_s$, as one sees in degree one. Proposition~\ref{prop:directions}
now gives connectedness and the upper bound. Lemma~\ref{lem:cover}
applies with $k=4$ and $n=3$. Thus the eigenfunction of
Section~\ref{subsec:even} lifts from a component of $D(4,q)$
through $\B_3$, giving the reverse bound.
\end{proof}

\section{The fibre of a closed walk}\label{sec:return}

We now change the scale so that both elementary updates have degree
one. We want to express every matrix visible at a given precision
as a short alternating product of these updates. We begin with the
identity, where we can use the symmetry of a closed walk.

\subsection{A word map}
For a new variable $X$ let
\[
    B^*(X)=\diag(X,1)B(X^2)\diag(X^{-1},1)
\]
for the matrix $B$ of~\eqref{eq:columns}.
The diagonal entries are even series, the off-diagonal entries are
odd and the constant matrix is $I$. Parity always refers to the
exponents of monomials, also in characteristic two.
The elementary changes of Lemma~\ref{lem:columns} become
\[
     U_X(a)=I+aXE_{12},\qquad V_X(b)=I+bXE_{21}.
\]
For any $N\ge3$, let $G_N$ be the group of matrices modulo $X^N$
with these parities, constant matrix $I$ and determinant one.
The upper left entry is a unit, so it and the two off-diagonal entries
can be chosen freely and then the determinant fixes the fourth entry.
Thus $G_N$ is an affine space of dimension
\[
    m_N=2\lfloor N/2\rfloor+\lfloor(N-1)/2\rfloor .
\]
Over any field put
\[
  W(a)=U_X(a_1)V_X(a_2)\cdots U_X(a_{2N-1})V_X(a_{2N}),\qquad
  \Phi_N(a)=W(a)\pmod{X^N},
\]
where every $a_i$ is nonzero. The expected fibre dimension is
$s_N=2N-m_N=\lceil N/2\rceil+1$.

\begin{theorem}\label{thm:factor}
Let $N\ge3$, $s_N=\lceil N/2\rceil+1$ and $q\ge8\cdot 2^{13N/3}$.
For each $g\in G_N(F)$, the word map
$\Phi_N:(F^\times)^{2N}\to G_N(F)$ has at least
$q^{s_N}(1-\eps_N(q))$ preimages of $g$, where
\[
        \eps_N(q)=\frac{4^N}{\sqrt q}+
          \frac{5\cdot 2^{13N/3}+2^{3N+1}}q<1.
\]
In particular $\Phi_N$ is onto.
\end{theorem}

The proof occupies this section and the next. A closed walk at the
identity can be obtained quite easily over the algebraic closure.
Two further properties matter. The word map must be smooth somewhere
over the identity, and the smooth points we use must belong to a family
that Frobenius preserves. We need both properties before passing to
an arbitrary target.

\subsection{Recovering the letters}
Let $J$ interchange the two axes and put
\[
 H(a)=U_X(a)J=\begin{pmatrix}aX&1\\1&0\end{pmatrix}.
\]
As $J U_X(a)J=V_X(a)$, we have $W(a)=H(a_1)\cdots H(a_{2N})$.

\begin{lemma}\label{lem:chart}
The map $a\mapsto W(a)$ identifies $(\GM)^{2N}$ with an open
subset of the space of polynomial matrices with the specified
parities, constant term $I$, determinant one and entrywise degree
bounds
\[
                  \begin{pmatrix}2N&2N-1\\2N-1&2N-2\end{pmatrix}.
\]
\end{lemma}

\begin{proof}
More generally, a product of $L$ factors $H$ has degree bounds
$L,L-1,L-1,L-2$ in row order, constant term $J^L$ and determinant
$(-1)^L$. The diagonal entries have parity $L$ and the other entries
have opposite parity. Write the entries as $A,B,C,D$. For $L=1$
the last degree bound means $D=0$. For $L\ge2$ multiplication gives
\[
 A_0=[X^L]A=\prod_{i=1}^L a_i,\qquad
 C_0=[X^{L-1}]C=\prod_{i=2}^L a_i,\qquad
 [X^{L-2}]D=\prod_{i=2}^{L-1} a_i .
\]
For the last identity write the product as $H(a_1)M'H(a_L)$.
Its lower right entry is $M'_{11}$, with $M'=I$ if $L=2$.

Conversely, impose the displayed conditions for length $L$ and
require $A_0 C_0\ne0$. Put $a=A_0/C_0$. Multiplying on the left
by $H(a)^{-1}$ replaces the two rows by
\[
                      (C,D),\qquad (A-aXC,B-aXD).
\]
The first subtraction cancels the term of degree $L$. The second
cancels the term of degree $L-1$ by the coefficient of $X^{2L-2}$ in
$AD-BC$. Parity gives exactly the degree bounds for length $L-1$.
The other conditions pass to this shorter matrix as well. At length
one the remaining matrix is $H(a)$ and we require $a\ne0$.

We call this open subset the \emph{word chart}. After clearing
the preceding denominators, its successive tests amount to inverting
a product of polynomials. The inverse uses only divisions by units
there. Thus the two maps are inverse over every commutative coefficient
ring on this open set, including the dual numbers used below.
\end{proof}

\subsection{One geometric return}
Work over the algebraic closure of $F$ of characteristic $p$. Write
$N=np^e$ with $p\nmid n$. Choose $\omega$ of order $2n$ if $p$ is odd
and of order $n$ otherwise. In both cases the order is prime to $p$.
Take the alternating product $W_0$ of length $2n$ with letters
$1,\omega,\ldots,\omega^{2n-1}$. Their product is the nonzero
coefficient of $X^{2n}$ in $(W_0)_{11}$, so $W_0\ne I$. A cyclic
shift of the letters gives
\[
            J W_0(\omega X)J=U_X(1)^{-1}W_0(X)U_X(1).
\]
Let $Z$ be the first nonzero coefficient of $W_0-I$, in degree $j$.
Conjugation by $U_X(1)\equiv I\bmod X$ leaves this coefficient
unchanged, so $\omega^j JZJ=Z$. Applying this twice gives
$\omega^{2j}=1$. Hence $n\mid j$, since $n$ is odd when $p=2$.
Repeating the word $p^e$ times gives a
return with every letter nonzero, since
\[
       W_0^{p^e}=I+(W_0-I)^{p^e}\equiv I\pmod {X^N}.
\]
This includes $n=1$. We use this point only to show that the open
set of Lemma~\ref{lem:chart} meets the return fibre. It might itself
be singular.

\subsection{Factoring one residual polynomial}\label{sec:residual}
In the matrix space of Lemma~\ref{lem:chart} impose $W\equiv I\bmod
X^N$ and $c=[X^{2N}]W_{11}\ne0$. Write $W=I+X^N T$. The relation
$\operatorname{tr} T+X^N\det T=0$, together with $\deg T_{22}\le N-2$,
forces
\[
 T=\begin{pmatrix}cX^N-S&P\\Q&S\end{pmatrix},\qquad
                 PQ=c+cX^N S-S^2.
\]
Indeed $\operatorname{tr}T$ has degree at most $N$ and is divisible
by $X^N$, so it equals $cX^N$. This eliminates one entry of $T$.

Set $t=X^2$. The remaining equation has the form $fh=R$.
\begin{itemize}
\item If $N=2r$, write $S=s(t)$, $P=Xf(t)$, $Q=Xh(t)$.
Then $\sigma=s(0)\ne0$, $c=\sigma^2$, and
\[
            R(t)=\frac{c+ct^r s(t)-s(t)^2}{t},\qquad m=r-1 .
\]
\item If $N=2r+1$, write $S=Xs(t)$, $P=f(t)$, $Q=h(t)$.
Here $c\ne0$ is free, and
\[
             R(t)=c+c t^{r+1}s(t)-t s(t)^2,\qquad m=r .
\]
\end{itemize}
The degree bounds are $\deg s\le r-1$ and $\deg f,\deg h\le m$.
These substitutions are reversible coefficient by coefficient.
In particular, for even $N$ the constant equation eliminates $c$,
without taking a square root.

On the word chart, Lemma~\ref{lem:chart} gives
\[
 [t^{r-1}]s=[X^{2N-2}]W_{22}=\prod_{i=2}^{2N-1}a_i\ne0 .
\]
We henceforth impose $\deg s=r-1$. In both cases the displayed
formulas give $[t^{2m}]R=c[t^{r-1}]s\ne0$. Thus both factors have
degree $m$. The parameters for $R$ vary in an open subset of
affine space of dimension $b=r$ for even $N$ and $b=r+1$ for odd $N$.

\begin{lemma}\label{lem:sqfree}
For $N\ge3$ let $\mathcal F_N$ be the space of factorizations
$fh=R$ in the two cases above, with $c\ne0$, $\deg s=r-1$ and
$\deg f=\deg h=m$. Put $b=\lceil N/2\rceil$ and $s_N=b+1$.
Every geometric component of $\mathcal F_N$ has dimension $s_N$
and contains a point with $R$ squarefree.
\end{lemma}

\begin{proof}
Let $\pi$ forget the factors $f,h$. Its fibres have dimension one,
since the choices of a monic divisor are finite and only a nonzero
scalar remains free. The $2m+1$ coefficient equations in $b+2(m+1)$
parameters give the first inequality below for each component $Y$.
The fibre dimension bound gives the second.
\[
          b+1\le\dim Y\le\dim\overline{\pi(Y)}+1\le b+1 .
\]
Thus every component dominates the parameter space. It remains to
show that $R$ is generically squarefree.

Fix $\sigma$ in the even case and $c$ in the odd case. At a
possible repeated root $t_0\ne0$, the equation $R(t_0)=0$ is quadratic
in $u=s(t_0)$. If $u$ is a simple root of this quadratic, then
$R'(t_0)=0$ determines $s'(t_0)$ by the chain rule. For even
$N\ge6$ use the coefficients of $t,t^2$, and for odd $N\ge5$
those of $1,t$. The determinants for evaluation and differentiation
are $t_0^2$ and $1$, respectively. Thus the two constraints are
independent, leaving positive codimension even after varying $t_0$.
The quadratic discriminants, after clearing the denominator, are
$c^2t_0^{2r}+4c$ and $c^2t_0^{2r+2}+4ct_0$, respectively.
Neither is identically zero. At the finitely many exceptional
$t_0$, prescribing $s(t_0)$ alone suffices.

At zero, $R(0)=c$ for odd $N$. For even $N$ write $s_1=[t]s$.
Then $R(0)=-2\sigma s_1$. In characteristic two, zero is generically
a simple root, since $[t]R=-s_1^2$ for $r\ge3$ and
$[t]R=\sigma^3-s_1^2$ for $r=2$.

For $N=3$ and $4$ there is just one free coefficient $u$. With
$s=u$ and $s=\sigma+ut$, respectively, the discriminants of $R$ are
\[
               u^4-4c^2u,\qquad
               (\sigma^3-u^2)^2+8\sigma^3u^2 .
\]
Neither vanishes identically in any characteristic.
\end{proof}

\subsection{A smooth family over the ground field}
\begin{proposition}\label{prop:smooth}
Over $\overline F$, the fibre of $\Phi_N$ over $I$ contains a
nonempty irreducible subset preserved by Frobenius on which
$d\Phi_N$ is surjective.
\end{proposition}

\begin{proof}
Take a component of $\mathcal F_N$ containing the geometric return.
The word chart meets it, and so does the squarefree locus by
Lemma~\ref{lem:sqfree}. These nonempty open subsets intersect.
We may also arrange $f(0)\ne0$. Indeed $f$ and $h$ cannot both vanish
at zero when $R$ is squarefree. Transposition interchanges the two
factors and preserves the chart, since each $H(a_i)$ is symmetric
and hence $W(a_1,\ldots,a_{2N})^T=W(a_{2N},\ldots,a_1)$.

Over $\overline F$, replacing $X$ by $\lambda X$ multiplies $\sigma$
by $\lambda^N$ for even $N$ and $c$ by $\lambda^{2N}$ for odd $N$.
This preserves all three open conditions. Normalize $\sigma=1$ or
$c=1$, respectively. In either case $c=1$. A nonzero root $t$ of $f$
now supplies a point $(t,s(t))$ on the curve
\begin{equation}\label{eq:curve}
    u^2-t^r u=\begin{cases}
      1 & N=2r,\\
      1/t & N=2r+1
    \end{cases}
    \qquad (t\ne0).
\end{equation}

This curve is geometrically irreducible. In odd characteristic the
discriminant $t^{2r}+4$ in the even case has roots of odd multiplicity.
Indeed, removing the largest power of the characteristic from the
exponent leaves a separable binomial. In the odd case the discriminant
$t^{2r}+4/t$ has a simple pole at zero. Neither is a square. In
characteristic two, $v=u/t^r$ gives $v^2+v=t^{-N}$. Replacing $v$
by $v+t^{-a}$ replaces a right side $t^{-2a}$ by $t^{-a}$.
Eventually the pole has odd order, impossible for $v^2+v$ with $v$
rational.

Take $m$ ordered points $(t_i,u_i)$ on~\eqref{eq:curve} with distinct
first coordinates. Interpolate $s(t_i)=u_i$, adding $s(0)=1$ for
even $N$. These are exactly $r$ conditions on a polynomial of degree
at most $r-1$. For a further parameter $\alpha\ne0$ put
\[
               f(t)=\alpha\prod_{i=1}^m(t-t_i),\qquad h=R/f.
\]
By ordering the roots of $f$ we recover every normalized squarefree
point with $f(0)\ne0$. Hence the conditions on the degree of $s$,
squarefreeness and the word chart pick out a nonempty open subset
of the product of $m$ copies of the curve and $\GM$. Its image in
the word chart is irreducible. The curve, interpolation map and open
conditions are all defined over $F$, so the image is preserved by
the $q$-power Frobenius.

Finally compute the tangent space in the \emph{unnormalized}
factorization space. At these points $f$ and $h$ are coprime, so
\[
                (\dot f,\dot h)\longmapsto h\dot f+f\dot h
\]
maps pairs of polynomials of degree at most $m$ onto the polynomials
of degree at most $2m$. Indeed its kernel consists of the scalar
multiples of $(f,-h)$. The full differential of $fh-R$ therefore
also has rank $2m+1$. This leaves tangent dimension
$b+2(m+1)-(2m+1)=b+1=s_N$. By Lemma~\ref{lem:chart} and the
reversible coefficient eliminations this tangent space is
$\ker d\Phi_N$. Thus $d\Phi_N$ has rank $2N-s_N=m_N$.
This computation never differentiates the normalization in $\lambda$,
which can be inseparable.
\end{proof}
\section{From returns to prescribed targets}\label{sec:target}

\subsection{Contracting a target to the identity}
Fix $g\in G_N(F)$. Consider the one-parameter family
\[
 \mathcal X_g=\{(a,z)\in(\GM)^{2N}\times\Am^1:
                                  \Phi_N(a)=g(zX)\}.
\]
At $z=0$ the right side is $I$. At $z\ne0$ the change of variables
$(a,z)\mapsto(a/z,z)$ identifies this open part of $\mathcal X_g$
with $\Phi_N^{-1}(g)\times\GM$, since scaling every letter scales $X$.

\begin{lemma}\label{lem:descent}
For $N\ge3$ and $g\in G_N(F)$, the fibre
$\Phi_N^{-1}(g)\subseteq(\GM)^{2N}$ has a geometrically irreducible
component of dimension $s_N$ defined over $F$.
\end{lemma}

\begin{proof}
Work over $\overline F$. Along the subset of Proposition~\ref{prop:smooth}
at $z=0$, the Jacobian of the $m_N$ equations already has full row
rank in the letter variables. Thus every such point is smooth in
$\mathcal X_g$ of local dimension $s_N+1$. It is also smooth in
the fibre at zero of dimension $s_N$. The unique component of the
total space through it has larger local dimension, so it cannot be
contained in that fibre.

The irreducible subset is covered by the finitely many closed
intersections with the components, so it lies in one component $Y$.
Uniqueness at a smooth point and invariance of the subset under
$q$-power Frobenius show that Frobenius fixes $Y$. The isomorphism
above is defined over $F$. It identifies the nonempty open part
of $Y$ over $z\ne0$ with the product of a geometric component of
$\Phi_N^{-1}(g)$ and $\GM$. This component has dimension $s_N$ and
is fixed by Frobenius, so it descends to $F$.
\end{proof}

The argument only used a family over $F$ in the return fibre. It did
not require an $F$-rational smooth return word.

\subsection{An explicit field size}
\begin{proof}[Proof of Theorem~\ref{thm:factor}]
Take the closure $Z$ of the component in Lemma~\ref{lem:descent}
in the polynomial matrix space of Lemma~\ref{lem:chart}, fixing
$W\equiv g\bmod X^N$. It is a component of the affine zero set
given by the coefficient equations, since we took the closure of
a component in an open set.

The determinant equations in degrees below $2N$ are linear after
fixing the coefficients below $N$. A product of two unknown terms
has degree at least $2N$. Only the $N$ equations in even degrees
$2N,2N+2,\ldots,4N-2$ can therefore be quadratic. By affine
B\'ezout~\cite[arXiv v2, Theorem~1.1]{LR}, $\delta=\deg Z\le2^N$.

There is also a simple bound for the cost of the open conditions.
Perform the elimination of Lemma~\ref{lem:chart} without dividing.
Let $R_1,R_2$ be the current rows and $A_0,C_0$ the leading
coefficients of their first entries in the prescribed degrees.
Use
\[
             R_2,\qquad C_0R_1-A_0 X R_2
\]
as the next two rows. Where the tests pass, each row is a nonzero
scalar multiple of the ordinary residual row. Indeed, independent
rescalings of the two input rows multiply the second output row by
the product of the two scalars. After $j$ steps every coefficient
has degree at most $2^j$ in the original entries. There are two
tests per step down to length two and one final test at length one.
Their product is nonzero throughout the chart and has degree at most
\[
 \sum_{j=0}^{2N-2}2\cdot 2^j+2^{2N-1}=3\cdot2^{2N-1}-2<2^{2N+1}.
\]

Write $s=s_N$. For $q>2(s+1)\delta^2$, the estimate of Cafure and
Matera~\cite[Theorem~7.1]{CM} gives
\[
 \bigl|\,|Z(F)|-q^s\bigr|<(\delta-1)(\delta-2)q^{s-1/2}
                             +5\delta^{13/3}q^{s-1}.
\]
Since the chart meets $Z$, the excluded locus has dimension at most
$s-1$. Its cumulative degree (the sum of the degrees of its
irreducible components) is at most $\delta\,2^{2N+1}$. Thus we lose at
most $\delta\,2^{2N+1}q^{s-1}$ points by~\cite[arXiv v2, Theorems~1.1
and~2.1]{LR} or~\cite[(1) and Lemma~2.1]{CM}. The remaining points
correspond bijectively to words on this component. This proves the stated lower
bound. For $N\ge3$ and $q\ge8\cdot2^{13N/3}$, we have
$q>2(N+2)4^N\ge2(s+1)\delta^2$. The three terms in $\eps_N(q)$
are at most $1/4$, $5/8$ and $1/64$, with sum $57/64<1$.
\end{proof}
\section{Distances and walks}\label{sec:walk}

Return to $k\ge4$ and $N=\lceil k/2\rceil+2$. We first specify the
precision at which a polynomial matrix records an edge.

\subsection{What the last coordinate can hide}
In the scaled matrix the entries are
\begin{equation}\label{eq:scaled}
 B^*=\begin{pmatrix}
 1+p_2 X^2+\sum_{j\ge0}p_{4j+6} X^{2j+4}
 &mX+l_4 X^3+\sum_{j\ge0}l_{4j+8} X^{2j+5}\\
 xX+\sum_{j\ge0}p_{4j+3} X^{2j+3}
 &1+l_2 X^2+\sum_{j\ge0}l_{4j+5} X^{2j+4}
 \end{pmatrix}.
\end{equation}
Thus $x,m$ occur in degree one, $p_2,l_2$ in degree two. For $i\ge2$
the coordinates with indices $2i-1$ and $2i$ occur in degree $i+1$,
in the bottom and top row respectively. The remaining coordinates
are recovered by incidence. For example, in the point normalization
$B^*U_X(-m)$ the second column is
\[
 \vcol{-p_4X^3-\sum_{j\ge0}p_{4j+8}X^{2j+5}}
       {1-p_2 X^2-\sum_{j\ge0}p_{4j+5}X^{2j+4}} .
\]
The first column is unchanged. In particular, a point determines its
normalized matrix modulo $X^N$ except possibly for the top-row term
in degree $N-1$ when $k$ is odd.

\begin{lemma}\label{lem:return}
Let $k\ge4$ and $N=\lceil k/2\rceil+2$. A word $W$ of edge changes
in $D(k,q)$ returns to its initial edge exactly when, modulo $X^N$,
\[
 W\equiv
 \begin{cases}
  I+\xi X^{N-1}E_{12}\ \text{for some }\xi\in F & k\equiv3\pmod4,\\
  I &\text{otherwise}.
 \end{cases}
\]
\end{lemma}

\begin{proof}
A fixed edge specifies~\eqref{eq:scaled} through degree $N-1$,
except for the coordinate of index $k+1$ if $k$ is odd. Thus the
matrices $B^*$ and $B^* W$ agree up to the indicated precision,
allowing this possible exception. Since $B^*(0)=I$, cancellation
on the left preserves a discrepancy in just that position. When
$k\equiv1\bmod4$ we have $W\equiv I+\xi X^{N-1}E_{11}$, so
$1=\det W\equiv1+\xi X^{N-1}$ forces $\xi=0$. When $k\equiv3\bmod4$
the discrepancy is in position $12$.
Conversely such a discrepancy leaves all the given coordinates
unchanged.
\end{proof}

\subsection{A short word cannot fix the bottom row}
\begin{lemma}\label{lem:short}
Let $2\le L\le 2N-2$ be even. Suppose an alternating product $W$ of
length $L$ starts with $U_X$ and all parameters except possibly the
first are nonzero. Then the bottom row of $W$ is different from
$(0,1)$ modulo $X^N$.
\end{lemma}
\begin{proof}
Move the last $j=\min(L-1,N-1)$ letters to the other side,
writing $W=A C^{-1}$. If the bottom row were $(0,1)$ modulo $X^N$,
the bottom rows of $A$ and $C$ would agree to that precision.
The prefix $A$ is nonempty. Its first $U_X$ leaves the bottom row
unchanged, so this row has degree at most $L-j-1<j$.
In contrast, $C$ starts with $V_X$ and has $j$ nonzero letters.
Its bottom row has degree exactly $j$, since taking the degree-one
term in each factor gives a nonzero entry in that row. As $j<N$,
this discrepancy is visible.
\end{proof}

In particular this proves the girth lower bound in our range.
A shorter cycle would give such a product returning to its initial
edge, contrary to Lemma~\ref{lem:return}. To get its parameters,
start on the edge, change the line at its point and continue round
the cycle until the initial edge is reproduced.

\begin{proof}[Proof of Theorem~\ref{thm:diam}]
Fix any point and choose the incident edge with $m=0$, with matrix
$B^*$. Every edge of its component is reached by a sequence of
changes, hence has a representative $B^*g$ modulo $X^N$ for some
$g\in G_N(F)$. Given a target line, take an edge on it and factor
its $g$ by Theorem~\ref{thm:factor}. The first $U_X$ chooses a line
through the initial point, the next $V_X$ a point on this line, and
so on. The last $V_X$ preserves the target line, so we reach that
line within $2N-1$ steps. This holds for every point and line in
the component. For two points, take a final step from a line incident
with the target. For two lines, first step to a point on the initial
line. Either way the distance is at most $2N$.

Now take the edge represented by $B^*(I+X^3E_{12})$, which exists
in the component by Theorem~\ref{thm:factor}. Its line coordinate
$m$ is zero, and its point is different from the initial one since
the coefficient $-p_4$ in the point normalization has increased by one.
Suppose a shortest path to this new point has length $L<2N$.
Its update word $W$
starts with $U_X$ and ends with $V_X$. All parameters except possibly
the first are nonzero. A zero after the first change would retrace an edge.

Let $m'$ be the terminal line coordinate. The point normalizations
$B^* W U_X(-m')$ and $B^*(I+X^3E_{12})$ agree modulo $X^N$ except
possibly in the top row in degree $N-1$. Cancelling $B^*$ preserves
that exception. Right multiplication by $U_X(m')$ fixes the row
$(0,1)$. Hence $W$ has bottom row $(0,1)$ modulo $X^N$, contrary
to Lemma~\ref{lem:short}.
\end{proof}

\subsection{Sets of mutually distant points}
The proof gives more than one extreme pair. Set $\eta=1$ if
$k\equiv3\bmod4$ and $\eta=0$ otherwise.

\begin{corollary}\label{cor:pack}
Under the hypotheses of Theorem~\ref{thm:diam}, each component contains
$q^{\lfloor N/2\rfloor-1-\eta}$ points at pairwise distance $2N$.
This is asymptotically best possible as $q$ grows with
$k$ fixed.
\end{corollary}
\begin{proof}
With $B^*$ as above use all matrices $B^*(I+P(X)E_{12})$ where
$P$ ranges over odd polynomials supported in degrees $3$ through
$N-1-\eta$. Each gives an edge with $m=0$ by
Theorem~\ref{thm:factor}. They are distinct by Lemma~\ref{lem:return}
applied to relative changes, hence their points are distinct.
Starting at one of these edges, the relative displacement to another
is again an upper shear, with bottom row $(0,1)$. The lower bound
argument works unchanged.

In fact Lemma~\ref{lem:return} and Theorem~\ref{thm:factor} show that
the component has $q^{m_N-\eta}$ edges. Every $g\in G_N(F)$ gives
an edge by reading $B^*g$. Two give the same edge exactly when their
relative matrix lies in the subgroup displayed in Lemma~\ref{lem:return},
of order $q^\eta$. Thus each side has $q^{m_N-1-\eta}$ vertices.
A set at pairwise distance $2N$ lies on one side. Its spheres of
radius $N-1$ are disjoint and all lie in the same bipartition class.
Each has size $q(q-1)^{N-2}$ by the girth bound.
Since $m_N-N=\lfloor N/2\rfloor-1$,
this gives an upper bound of
$q^{\lfloor N/2\rfloor-1-\eta}(1-1/q)^{2-N}$.
\end{proof}

\subsection{The last two coordinates}
When $4\mid k$ the two coordinates of highest degree give a small
metric space with an exact description. Changing either coordinate
alone takes longer than changing both.

\begin{proposition}\label{prop:grid}
Suppose $4\mid k$ and the hypotheses of Theorem~\ref{thm:diam} hold.
Fix the first $k-2$ coordinates of a point. All $q^2$ choices of the
last two coordinates are in the same component. Two distinct choices
are at distance $2N$ if they differ in one coordinate and $2N-2$ if they
differ in both. In the latter case the number of shortest paths between
them is $q^{N/2}+O_N(q^{N/2-1/2})$, uniformly in the two choices.
\end{proposition}

\begin{proof}
Here $N$ is even. Put $M=N-1=2r+1$. At slope zero the last two
coordinates are $p_{k-1}$ and $-p_k$ in the lower left and upper
right entries of degree $M$, respectively. Thus the relative matrix
of two choices is
\[
                g=I+X^M(bE_{12}+aE_{21})\pmod{X^N}.
\]
It is central in $G_N$. All choices occur by Theorem~\ref{thm:factor}.

A path of length $L$ gives an alternating word $W$ of length $L+1$
representing $g$, including the last upper update to restore slope
zero. The diagonal entries of $W-I$ have order at least $N$.
Both off-diagonal entries are odd polynomials, so their terms
beyond degree $M$ start at degree at least $N+1$, as $N$ is even.
Since $2-\operatorname{tr}W=\det(W-I)$, we obtain
\[
              \operatorname{tr}W\equiv 2+abX^{2M}\pmod {X^{2N}} .
\]
The trace has degree at most $L$ since it is even and $L$ is even.
If $ab=0$ and $L\le 2N-2$, the trace is therefore identically two.
Delete zero letters and combine consecutive letters of the same type,
including cyclically by conjugation. These conjugations preserve the
residue $g$ because it is central. A reduced cyclic word of length
$d\ge2$ has even length, and its trace has degree $d$ by multiplication
of the leading terms. One surviving letter would give a nonzero
coefficient of $X$, unchanged by conjugation since all constant terms
are $I$. The empty word gives $g=I$. This proves the first distance.

Suppose $ab\ne0$. The trace forces $L\ge 2M$ since $L$ is even.
To obtain equality, count alternating nonzero words of length $2M$
starting with $U_X$ that give $g$. These are returns at precision $M$
with two prescribed coefficients at the next degree. In the odd case
of Section~\ref{sec:residual} they satisfy
\[
       c=ab,\quad f(0)=b,\quad h(0)=a,\qquad
       fh=c+ct^{r+1}s-ts^2 .
\]
Here $M\ge3$, $r=(M-1)/2\ge1$. Write $R$ for the right side.
Over $\overline F$ the open set where $R$ is squarefree of degree
$2r$ and the word chart holds is nonempty. Start with the family
in Proposition~\ref{prop:smooth} at precision $M$. Scaling $X$ by
$\lambda$ multiplies the leading coefficient $c$ by $\lambda^{2M}$,
so we can prescribe $c=ab$. Conjugating by $\diag(\mu,1)$ multiplies
the upper letters by $\mu$ and the lower ones by $\mu^{-1}$. It
replaces $(f,h)$ by $(\mu f,\mu^{-1}h)$ without changing $R$ or
leaving the chart. We can thus set $f(0)=b$, which forces $h(0)=a$.

To see that this open set is geometrically irreducible, choose
the $r$ ordered roots of $f$ and the corresponding values of $s$
on the curve $u^2-ct^r u=c/t$. In odd characteristic the discriminant
has a simple pole at zero. In characteristic two, $v=u/(ct^r)$ gives
$v^2+v=c^{-1}t^{-M}$, whose pole has odd order. Both arguments prove
geometric irreducibility. Interpolation fixes $s$, and $f(0)=b$
fixes the scalar in $f$. The resulting open subset of the product
of $r$ curves maps onto our open set with finite fibres. The image is open
in the matrix space cut out by the determinant and prescribed
coefficients. Its closure $Z_g$ is therefore a geometrically
irreducible component of dimension $r$. The equations and the
open conditions are defined over $F$, so $Z_g$ is defined over $F$.

The two extra coefficient conditions are linear, so the degree
$\delta$ of $Z_g$ is at most $2^M$ by the argument of
Section~\ref{sec:target}. Since
$q\ge8\cdot2^{13N/3}>2(r+1)\delta^2$, the two-sided estimate there
applies. Removing only the complement of the word chart gives at
least $q^r(1-\eps_M(q))$ words. There are at most
$q^r+O_M(q^{r-1/2})$ on this component.

Any remaining word has nonsquarefree $R$. For each fixed $c\ne0$
the discriminant of $R$ is a nonzero polynomial in the $r$ coefficients
of $s$ by the construction above. Its degree is at most $8r-4$,
since the discriminant has degree $4r-2$ in the coefficients of $R$
and each of these has degree at most two. Thus there are
$O_M(q^{r-1})$ exceptional choices of $s$. Each permits at most
$\binom{2r}{r}$ monic divisors of degree $r$ even with multiplicities,
and $f(0)=b$ fixes the scalar.

Finally, moving the last upper update to the front preserves $g$ by
centrality. Combine it with the first update. The resulting $2M$
letters are all nonzero by the trace degree. Conversely, split the
first parameter into two summands and move one to the end. The first change may be zero, since it merely selects the first
line. The last change may also be zero. Each of the $q$ splits
gives a path of length $2M$ to the required point,
with its last update restoring slope zero. These paths are distinct
since a path determines all its changes. This gives the claimed
number as $r+1=N/2$.
\end{proof}

\subsection{Separation of the nonbacktracking walk}
Fix an oriented edge in a component. At each step move to a uniformly
chosen next oriented edge other than the reverse. Let $\mu_j$ be the law
at time $j$, and $\pi_j$ uniform on the edges in this component
oriented as required by parity. The separation at time $j$ is
\[
                   \operatorname{sep}(j)=1-\min_e\frac{\mu_j(e)}{\pi_j(e)},
\]
where the minimum runs over the support of $\pi_j$.

\begin{theorem}\label{thm:mix}
Under the hypotheses of Theorem~\ref{thm:diam}, for every initial oriented edge,
\[
 \operatorname{sep}(j)=1\quad(0\le j<2N),\qquad
 \operatorname{sep}(j)\le\eps_N(q)\quad(j\ge2N).
\]
\end{theorem}

\begin{proof}
At time zero any other edge is missed. Suppose the initial
undirected edge recurs at time $0<j<2N$. For even $j$ its initial
vertex recurs after $j$ steps. For odd $j$ its terminal vertex recurs
after $j-1$ steps, with $j=1$ excluded by nonbacktracking. Taking
a shortest repeated segment gives a cycle of length less than $2N$,
a contradiction.

At time $2N$, starting with an edge entering its point, the successive
first-coordinate differences are independent uniform nonzero letters
of $\Phi_N$. Starting the other way exchanges $U_X,V_X$, which is
conjugation by $J$. By Theorem~\ref{thm:factor}, every group element
has probability at least
\[
        \frac{q^{s_N}(1-\eps_N(q))}{(q-1)^{2N}}
                  \ge q^{-m_N}(1-\eps_N(q)).
\]
By Lemma~\ref{lem:return} every edge has the same number of preimages,
so the uniform distribution on the group induces $\pi_{2N}$.
Each subsequent step sends $\pi_j$ to $\pi_{j+1}$, preserving the
lower bound on the probability ratio.
\end{proof}
In particular there is a return at time $2N$. Together with
Lemma~\ref{lem:short} this recovers the known girth $2N$ in the range
of Theorem~\ref{thm:diam}. For earlier results with smaller field
thresholds see~\cite{Agirth,ZMCTJ}.
\section{How many shortest cycles pass through an edge?}\label{sec:count}

Yang, Cai, Zhang and Sun~\cite[Problem~1]{YCZS} ask for the number
of shortest cycles through an edge. In dimension four they find
$(q-1)^2(q-3)$ such 8-cycles for odd $q>3$, but $(q-1)^2(2q-3)$
for even $q$. Is the factor two peculiar to dimension four?

For odd $q$ with $N\le q$, AFTD~\cite[\S3]{Acount} gives the
uniform estimate $q^{s_N+\eta}+O(Nq^{s_N+\eta-1})$ for cycles of
length $2N$. Its discussion asks for an analogue in characteristic
two. For even $q\ge4$ the girth is known to equal $2N$ in every
dimension~\cite{ZMCTJ}. The following theorem explains which
dimensions exhibit the doubling. Recall that $\eta=\one_{k\equiv3\bmod4}$.

\begin{theorem}\label{thm:cycles}
For $k\ge4$ and $q$ even, the number of simple $2N$-cycles containing
a fixed edge of $D(k,q)$ is
\[
              (1+\one_{4\mid k})q^d+O(Nq^{d-1}),\qquad d=s_N+\eta .
\]
The implied constant is absolute. For $N>q$ the count is
$O(q^d(1+\log_q N))$.
\end{theorem}

We follow three ideas of the odd-field argument in~\cite[\S4]{Acount}:
stratify by degree, shift to control failed divisions, and average
a signed first-order term. We shift the full return matrix, which
allows the two unequal precisions to be handled in the same way.
The factor two comes from a local calculation at $t=0$.

\subsection{A shift on return matrices}
Prescribe the first change to keep the point of the marked edge.
A nonzero return word of length $2N$ gives a simple cycle by the
girth lower bound $\ge2N$. Each cycle containing that edge gives one word, since
precisely one direction keeps the point at the first change.

Consider all matrices in the ambient polynomial space of
Lemma~\ref{lem:chart} with $c=[X^{2N}]A\ne0$, using the entries
$A,B,C,D$ in row order. We impose the return condition of
Lemma~\ref{lem:return} and initially omit the division tests. Call
the condition $W\equiv I\bmod X^N$ \emph{full}. For $N$ even there
are two more conditions, called \emph{upper} and \emph{lower},
allowing in degree $N-1$ an arbitrary multiple of $E_{12}$ or
$E_{21}$ respectively. The graph requires the upper condition for
$k\equiv3\bmod4$ and the full one otherwise. We use lower only in
the shift.

Call a matrix bad if $[X^{2N-1}]C=0$. On all other matrices put
\[
              a=\frac{c}{[X^{2N-1}]C},\qquad W'=H(a)^{-1} W H(a).
\]
The degree bounds are preserved by the elimination in
Lemma~\ref{lem:chart} followed by right multiplication by $H(a)$.
The new first row is $(aXC+D,C)$, so
\[
 [X^{2N}]W'_{11}=a[X^{2N-1}]C=c,\qquad W'_{12}=C .
\]
Here $\deg D\le2N-2$. Since $H(a)(0)=J$, the shift preserves the
full condition and exchanges upper and lower. It is injective,
because the trace is unchanged and we can recover
\[
 a=\frac{[X^{2N}]\operatorname{tr} W'}{[X^{2N-1}]W'_{12}},
 \qquad W=H(a)W'H(a)^{-1}.
\]

If the first $2N$ tests succeed, the matrix is in the word chart.
Indeed, after $j$ shifts let $P_j=H(a_1)\cdots H(a_j)$ and
$R_j=P_j^{-1}W$. The current matrix is $R_jP_j$. Inductively $R_j$
satisfies the bounds for length $2N-j$. The leading coefficients
in the first column of $R_jP_j$ are those for $R_j$ multiplied by
$\prod_{i\le j} a_i$, since the other products have smaller degree.
Thus the shift chooses the actual next elimination parameter.
In fact $2N-1$ successful tests suffice. The final letter is nonzero
since $a_1\cdots a_{2N}=c\ne0$. Conversely a nonzero word passes
all tests by cyclic rotation.
Consequently at most $2N$ times the largest bad count in the relevant
types must be subtracted from the initial count.

\subsection{The count at each degree}
In each type $\det(W-I)$ is divisible by $X^{2N}$ since the
off-diagonal orders sum to at least $2N$. Thus $\operatorname{tr}W=
2+cX^{2N}$. As in Section~\ref{sec:residual}, $t=X^2$ and
$r=\lfloor N/2\rfloor$. We retain the signs of the polynomial
identities to make the comparison transparent, though here $2=0$
and $-1=1$. For odd $N=2r+1$ we have
\[
 D=1+X^{N+1}s,\qquad B=X^N f,\qquad C=X^N h,\qquad
             fh=c+ct^{r+1}s-ts^2 ,
\]
where $\deg f,\deg h\le r$. For even $N=2r$ put $(u,v)=(0,0)$
in the full case, $(1,0)$ in the upper and $(0,1)$ in the lower.
Then
\[
 \begin{aligned}
  D&=1+X^Ns,\qquad B=X^{N+1-2u} f,\qquad C=X^{N+1-2v} h,\\
  t^{1-u-v}fh&=c+ct^r s-s^2,\quad
           \deg f\le r-1+u,\quad\deg h\le r-1+v .
 \end{aligned}
\]
In all cases $\deg s\le r-1$ and $A$ is recovered from the trace.
Neither right side can vanish identically, by comparison of leading
terms for $s\ne0$ and since $c\ne0$ for $s=0$.

Write $h=\alpha H_0$ with $\alpha\ne0$ and $H_0$ monic of degree $j$.
For a monic polynomial $T$ let $\rho_c(T)$ count solutions modulo $T$ of
\[
              s^2-ct^r s=\begin{cases}
                c/t&N\text{ odd},\\ c&N\text{ even}.
              \end{cases}
\]
For odd $N$ take $\rho_c(T)=0$ if $t\mid T$. Always set $\rho_c(1)=1$.
For $b=0,1$ put
\[
             A_b(j)=\sum_{c\in F^\times}\ \sum_{\substack{H_0\text{ monic}\\
                  \deg H_0=j}}\rho_c(t^bH_0).
\]
Table~\ref{tab:layers} lists the degree layers. In each row the bad
matrices are precisely the layers below the last one.
\begin{table}[htbp]
\centering
\caption{Return matrices before the division tests, by degree $j$ of $h$.}
\label{tab:layers}
\smallskip
\begin{tabular}{lccc}
\hline
 Condition & $j$ & Maximum $\deg s$ & Number at degree $j$\\ \hline
 Full, odd $N$  & $0,\ldots,r$   & $j-1$ & $(q-1)A_0(j)$\\
 Full, even $N$ & $0,\ldots,r-1$ & $j$   & $(q-1)A_1(j)$\\
 Upper          & $0,\ldots,r-1$ & $j$   & $q(q-1)A_0(j)$\\
 Lower          & $0,\ldots,r$   & $j-1$ & $(q-1)A_0(j)$\\ \hline
\end{tabular}
\end{table}
Indeed the bound on $\deg f$ gives the third column by comparing
leading terms, with degree $-1$ permitting only zero. Divisibility
then determines $f$. The bound on $\deg s$ allows a unique
representative of each solution class except in the upper row,
where a free leading coefficient gives $q$ choices. The scalar
$\alpha$ contributes $q-1$ throughout.

\subsection{The local calculation}
Fix $c\ne0$. Away from $t=0$ substitute $s=ct^r y$. The equation
becomes $y^2+y=c^{-1}t^{-N}$. For a monic irreducible $\pi\ne t$
of degree $e$ let $\chi_\pi$ be $(-1)$ raised to the absolute trace of
$c^{-1}t^{-N}$ in the residue field. The number of roots is
$1+\chi_\pi$, since $y\mapsto y^2+y$ has kernel of size two and image
the trace-zero space. Each root lifts uniquely to every power of $\pi$
because the derivative is one. The local factor in the generating
function for $\rho_c$ is therefore
\[
         1+(1+\chi_\pi)\frac{z^e}{1-z^e}
              =\frac{1-z^{2e}}{(1-z^e)(1-\chi_\pi z^e)}.
\]
Define
\[
  T_a(c)=\sum_{x\in\FF_{q^a}^\times}
       (-1)^{\tr_{\FF_{q^a}/\FF_2}(c^{-1}x^{-N})}.
\]
By the Chinese remainder theorem the local factors multiply, giving
\begin{equation}\label{eq:Euler}
 \sum_{\substack{H_0\ {\rm monic}\\t\nmid H_0}}\rho_c(H_0)z^{\deg H_0}
 =\frac{1-qz^2}{(1+z)(1-qz)}
      \exp\left(\sum_{a\ge1}T_a(c)\frac{z^a}a\right).
\end{equation}
To see the exponential, group $x$ by minimal polynomial. Each $\pi$
of degree $e\mid a$ contributes $e\chi_\pi^{a/e}$ to $T_a(c)$.
The other factors follow from the series $(1-qz)^{-1}$ for all
monic polynomials, omitting $\pi=t$.

Let $j_{\max}$ be the last degree in the relevant row of
Table~\ref{tab:layers}. In each even-$N$ row the powers $t^{l+b}$
that enter satisfy $l+b\le j_{\max}+b\le r$.
The congruence there is $s^2=c$, with
$q^{\lfloor(l+b)/2\rfloor}$ solutions. Hence through all the
required degrees the extra factor at $t$ in~\eqref{eq:Euler} is
\[
           \frac{1+z}{1-qz^2}\quad(b=0),\qquad
           \frac{1+qz}{1-qz^2}\quad(b=1).
\]
For odd $N$ no extra factor is needed. The two flags $(u,v)$
will no longer be used. With $u$ now a series variable, substitute
$z=u/q$. For fixed $c$, the series counting each degree $j$ with
weight $q^{-j}$ is therefore given modulo $u^{j_{\max}+1}$ by
\begin{equation}\label{eq:series}
 \frac{G_b(u)}{1-u}\exp\left(\sum_{a\ge1}\frac{T_a(c)}{a q^a}u^a\right),
\quad
 G_b(u)=
 \begin{cases}
 (1-u^2/q)/(1+u/q)&N\text{ odd},\\
 1&N\text{ even},\ b=0,\\
 (1+u)/(1+u/q)&N\text{ even},\ b=1 .
 \end{cases}
\end{equation}
The extra $u$ in the last numerator will double the leading term.

\subsection{Averaging the error}
\begin{proof}[Proof of Theorem~\ref{thm:cycles}]
Use the sum of absolute coefficients as a norm on absolutely
summable series. It is submultiplicative by the triangle inequality
for each convolution coefficient.
By geometric summation, $\|G_b\|=O(1)$ and
$\|G_b-(1+bu)\|=O(1/q)$. Every coefficient after multiplication
by $(1-u)^{-1}$ is bounded by the norm before multiplication.

Set $d_a=\gcd(N,q^a-1)$. We have
\[
             |T_a(c)|\le\min\{q^a,1+(d_a-1)q^{a/2}\}.
\]
Indeed the number of preimages of each element under $x\mapsto x^{-N}$
on the multiplicative group is the sum of the $d_a$ characters trivial
on the image. The trivial character contributes $-1$ to $T_a(c)$.
Each nontrivial character gives a Gauss sum of absolute value
$q^{a/2}$. To see this, expand the squared modulus and sum at fixed
ratio of the two arguments. The inner additive sum is $q^a-1$ for
ratio one and $-1$ otherwise.

First take $N\le q$. In the exponent of~\eqref{eq:series} write
$z_c=T_1(c)/q$ and denote the terms of degree at least two by $E_c$.
Then $|z_c|\le1$ and $\|E_c\|=O(N/q)$ by geometric summation.
Expanding the exponential gives
$\|\exp(z_cu+E_c)-1-z_cu\|=O(z_c^2+N/q)$. To see why we keep the
\emph{sign} of the linear term, write
\[
 G_b\exp(z_cu+E_c)-(1+bu)
 =\bigl(G_b-(1+bu)\bigr)+G_b z_cu
   +G_b\bigl(\exp(z_cu+E_c)-1-z_cu\bigr).
\]
Only the middle term needs cancellation, and $G_b$ is independent
of $c$. Orthogonality gives
\[
 \sum_{c\ne0}T_1(c)=-(q-1),\qquad
 \sum_{c\ne0}T_1(c)^2=q(q-1)d_1-(q-1)^2 .
\]
Indeed, on including frequency zero in the second sum we count
the pairs $x^{-N}=y^{-N}$, with weight $q$ each.
Thus the mean of $z_c$ is $-1/q$ and that of $z_c^2$ is $O(N/q)$.
After summing over the $q-1$ possible $c$, this proves
\[
              A_b(j)=q^{j+1}\big(1+b\one_{j\ge1}+O(N/q)\big).
\]
In every row of the table the layers below the last sum to
$O(q^{d-1})$. Applying the shift bound now gives the claimed error.
The only doubled top layer is the full case with even $N$, precisely
when $4\mid k$.

For $N>q$ put $J_0=\lceil2\log_q N\rceil$. In the exponent of~\eqref{eq:series} the norm through degree $J_0$ is bounded by
$1+\log J_0$ (natural logarithm) using $|T_a|\le q^a$.
The tail is $O(1)$ since
$Nq^{-J_0/2}\le1$. The exponential therefore has norm
$O(1+\log_q N)$. Summing all the degree layers gives the second
assertion without using the shift. Since $1+\log_q N=O(N/q)$
in this range, it also gives the first.
\end{proof}
\appendix
\section{From the arithmetic estimate to the finite inequality}\label{sec:lean}

The formalization uses Lean~4.34.1 and Mathlib~\cite{Lean,Mathlib}.
The two main results have separate inputs, \texttt{DiagramBound}
for the spectrum and \texttt{Factorization} for the diameter.
All declaration names below belong to the namespace \texttt{Ustimenko}.
We first derive the finite inequalities in \texttt{DiagramBound}
from Theorem~\ref{thm:input} for each $n\ge2$. The proof of
Theorem~\ref{thm:main} only needs the first two levels.

Take $M_\infty=E_{12}$ and $s\in\PP^1(F)=F\cup\{\infty\}$. For $i\ge1$
put
\[
 H_{s,i}=\{I+P(t)M_s:P\in tF[t],\ \deg P\le i\}\quad\text{in }K_n.
\]
Label level zero by $g\in K_n$ and level $i\ge1$ by $(g,s)$, identifying
$g$ modulo right multiplication by $H_{s,i}$. This extends the coset
description in Lemma~\ref{lem:induced} by replacing $B_1$ by $B_i$ and
using $w(1)$ for the infinite direction, which conjugates $E_{21}$ to
$-E_{12}$. An edge to the next level retains the same labels. In fact
$B_i\subset B_{i+1}$ for $i\ge1$, so the stabilizer of the upward
edge equals that of its lower vertex.

At level $i\ge1$ each vertex is represented by $q^{\min(i,n-1)}$ pairs $(g,s)$. Its stabilizer
in $\Delta_n$ has order $q^{\max(i-n+1,0)}$, since its elements at
$v_i$ have $a=1$ and $c$ divisible by $t^n$. Dividing the mass by the
number of labels gives $q^{-i}$. This also gives the weight per label
of an edge from level $i$ to $i+1$. At level zero each vertex and
each outgoing edge has weight one.

Fix $d\ge0$. Let $f_0(g)$ and $f_i(g,s)$ for $1\le i\le d$ be real
functions on the labels, invariant under the indicated identifications.
Suppose that the ordinary sum on the labels of each level vanishes.
Write $f_0(g,s)=f_0(g)$ in the edge sum. Then
\begin{equation}\label{eq:diagram}
 \left|\sum_{i=0}^{d-1} q^{-i}\sum_{g,s} f_i(g,s)f_{i+1}(g,s)\right|
 \le\sqrt q\left(\sum_g f_0(g)^2+
             \sum_{i=1}^d q^{-i}\sum_{g,s}f_i(g,s)^2\right).
\end{equation}
Indeed these functions extend by zero to a function with zero weighted
sum on each side. In the adjacency form, an edge contributes in both
orientations, each time with reciprocal edge stabilizer as weight by
orbit--stabilizer. Divide Theorem~\ref{thm:input} by two.

The predicate \texttt{DiagramBound} expresses~\eqref{eq:diagram}
for all depths, using $j=i-1$ for the positive levels and imposing
invariance one monomial at a time. The lemma
\texttt{DiagramBound.first} specializes it to $d=1$.

The declaration \texttt{eigenvalue\_bound} deduces
Theorem~\ref{thm:main} for the full adjacency matrix from this
inequality with $n=k+1$.

Two explicit eigenvectors require no arithmetic hypothesis.
For even $q\ge4$ and $k\ge4$, \texttt{sharp\_even} gives a nonzero
real eigenvector of the full matrix with eigenvalue $2\sqrt q$.
For odd square $q$ and $k\ge5$, \texttt{sharp\_odd\_square} gives
the same conclusion. At $q=4$ this eigenvalue is trivial.

With \texttt{DiagramBound}, the largest absolute eigenvalue of the
full matrix apart from $\pm q$ is $2\sqrt q$ for even $q>4$ and
$k\ge4$ by \texttt{exact\_even}. The corresponding equality for
odd square $q$ and $k\ge5$ follows from \texttt{exact\_odd\_square}
under the same spectral hypothesis. The passage to each component
in Corollary~\ref{cor:sharp} is proved in the text.

For the diameter, the input \texttt{Factorization} asks for an
alternating product of length $2N$, starting with an upper update
and allowing zero parameters. It ranges over matrices
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ over
$F[[t]]$ of determinant one with $a(0)=d(0)=1$, $c(0)=0$.
The predicate \texttt{Frame.SameJet} compares coefficients of $t^j$
in $a,d$ for $2j<N$, in $b$ for $2j+1<N$ and in $c$ for $2j\le N$.
In particular, $X^{-1}c(X^2)$ has no negative powers since $c(0)=0$,
and its $j$th coefficient from $c$ occurs in degree $2j-1<N$
exactly when $2j\le N$. Thus the predicate compares exactly the
entries visible modulo $X^N$ after rescaling, and
Theorem~\ref{thm:factor} supplies the input.
The declaration \texttt{component\_diameter} uses it to give the
greatest graph distance in the component of any specified vertex.
The girth lower bound \texttt{girth\_bound} needs no factorization.

The arithmetic estimate and its interpretation above, the geometric
proof of Theorem~\ref{thm:factor}, componentwise sharpness and
multiplicities, the application in Section~\ref{sec:korsky}, the packing
bound in Corollary~\ref{cor:pack}, the distances and path counts of
Proposition~\ref{prop:grid}, the walk estimates and the cycle count
are proved on paper. The supplement includes the formal statements
and instructions for checking them in \texttt{validation/README.md}.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.
\begingroup
\small\raggedright\urlstyle{same}

\endgroup
\end{document}